\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage{tikz,booktabs}
\usepackage[width=152mm,height=235mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{marine}{RGB}{26,71,102}
\hypersetup{colorlinks=true,allcolors=marine,pdftitle={CGI 92 — How Many Words Share the Same Local Counts? Sharp Bounds for Strings and Necklaces with Proportional Windows},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newcommand{\A}{\mathcal A}
\newcommand{\Cl}{\mathcal F}

\numberwithin{equation}{section}
\title[CGI 92 --- Local counts in strings and necklaces]{CGI 92 --- How Many Words Share the Same\\ Local Counts? Sharp Bounds for Strings and\\ Necklaces with Proportional Windows}
\author{Rui Hao}\date{}
\dedicatory{\upshape This is the ninety-second paper in the series \emph{Complex Geometry of Integers}.}
\begin{document}
\begin{abstract}
Two words are $k$-abelian equivalent if they have the same counts
of every contiguous factor of length at most $k$. We determine the
exact maximum class size when $n/k$ is bounded and $n-2k$ is
sufficiently large. We obtain a companion formula for circular
words up to rotation. Both maxima are asymptotic to
$\max_{r\ge2}(n-rk)_+^{r-1}$. Every class exceeding a fixed
fraction greater than one half of the maximum has a simple form.
A bounded number of distinct short words can be permuted freely,
and the remaining length can be distributed among separating runs
of one letter. The fraction one half is sharp for each
fixed upper bound $C>2$ on $n/k$, in both models.
\end{abstract}
\maketitle

\section{The maximum and the structure of large classes}

Take all $1{,}048{,}576$ binary strings of length $20$. Count
each contiguous block of lengths $1$ through $8$, including overlaps,
and discard its starting positions. At most six strings have the
same table. For necklaces, with wraparound and rotations identified,
the maximum is four among $52{,}488$ possibilities. Both maxima
here follow by exhaustive enumeration (Table~\ref{tab:finite}).

For a linear example, place a single $1$ in any of positions
$8$ through $13$ and fill the other positions with zeros.
For each length $j\le8$, every block with exactly one $1$ occurs
once, and the remaining $21-2j$ blocks are all zeros. On a circle,
use one isolated $1$ and one pair $11$. The two runs of zeros
between them have lengths $7+i$ and $10-i$ for $0\le i\le3$.
No eight-letter window sees both groups. The four arrangements
are distinct up to rotation because the isolated $1$ fixes a
starting point and we keep the orientation.

\begin{center}
\begin{minipage}{.995\linewidth}
\centering
\begin{tikzpicture}[x=1mm,y=1mm]
\foreach \idx in {0,...,3}{
  \begin{scope}[shift={({-54+36*\idx},0)}]
   \draw[marine!40,line width=.4pt] (0,0) circle[radius=11.2mm];
   \foreach \j in {0,...,19}{
     \pgfmathtruncatemacro{\bit}{(\j==0)||(\j==8+\idx)||(\j==9+\idx)}
     \ifnum\bit=1
       \fill[marine] ({90-18*\j}:11.2mm) circle[radius=1.45mm];
     \else
       \filldraw[fill=white,draw=marine!70,line width=.5pt]
         ({90-18*\j}:11.2mm) circle[radius=1.05mm];
     \fi
   }
   \node[font=\small] at (0,0) {$i=\idx$};
   \node[font=\small] at (0,-16) {$(\the\numexpr7+\idx\relax,\the\numexpr10-\idx\relax)$};
  \end{scope}
}
\end{tikzpicture}
\par\smallskip
\refstepcounter{figure}\label{fig:gaps}
\small\textsc{Figure \thefigure.} Filled beads are ones. Each pair gives the two zero-run
lengths read clockwise from the top. All four necklaces have the same local counts through length eight.
\end{minipage}
\end{center}

Fix a finite alphabet $\A$ of size $q\ge2$. For linear words of
length $n$ we count all occurrences, overlaps included, of all
factors of lengths $1,\ldots,k$. A class consists of all words
with the same counts. In the circular problem the words are taken
up to rotation, retaining orientation and length. Here we count
the length-$k$ factors starting at the $n$ positions around the
circle. These counts determine the shorter circular counts by
summing over extensions. Denote the largest class sizes by
$M_{\rm lin}(n,k)$ and $M_{\rm cir}(n,k)$.

Fix $a\in\A$. Call a nonempty word starting and ending in letters
different from $a$ an \emph{island} relative to $a$. Let $J_t$ be
the least total length of $t$ distinct islands over $\A$, with
$J_0=0$. This is independent of $a$. To compute $J_t$, use the
shortest lengths first, taking at most $q-1$ words of length one
and $(q-1)^2q^{j-2}$ of each length $j\ge2$.
For $p\ge2$ put
\[
 B_p(e)=
 \begin{cases}
 (p-1)!\displaystyle\binom{e+p-1}{p-1},& e\ge0,\\[3pt]
 0,&e<0 .
 \end{cases}
\]
\begin{theorem}\label{t:main}
For every fixed $C>2$ there is a constant $D=D(q,C)$ such that
for $2k+D\le n\le Ck$,
\begin{align}
 M_{\rm lin}(n,k)
   &=\max_{p\ge2} B_p\big(n-p(k-1)-J_{p-1}\big),\label{e:lin}\\
 M_{\rm cir}(n,k)
   &=\max_{p\ge2} B_p\big(n-p(k-1)-J_p\big).\label{e:cir}
\end{align}
In particular both maxima are asymptotic to
\begin{equation}\label{e:scale}
 H(n,k)=\max_{p\ge2}(n-pk)_+^{p-1}
\end{equation}
as $n-2k\to\infty$ with $n\le Ck$, where $x_+=\max(x,0)$.
\end{theorem}

All nonzero candidates have $p\le(n+1)/k$. For a linear word $w$
we use the circle $[\#w]$, where $\#$ is one new letter.
For the circular problem use the given circle. Write $N=n+1$ or
$N=n$, respectively.

\begin{theorem}\label{t:structure}
Fix $C>2$ and $0<\alpha<1/2$. For $n\le Ck$ and $n-2k$
sufficiently large in terms of $q,C,\alpha$, every class of size
greater than $(1/2+\alpha)H(n,k)$ has the following description
on the circle of length $N$. For some $a\in\A$ there are $p\ge2$
distinct islands $I_1,\ldots,I_p$ of total length $s<k$.
In the linear problem one island contains the unique $\#$.
The class consists precisely of the circles
\begin{equation}\label{e:form}
 \left[I_{\pi(1)}a^{k-1+e_1}\cdots I_{\pi(p)}a^{k-1+e_p}\right],
 \qquad e_i\ge0,\quad \sum e_i=N-p(k-1)-s ,
\end{equation}
with arbitrary cyclic order $\pi$ and integer exponents.
Its size is $B_p(N-p(k-1)-s)$. Every maximizing class uses
a minimizing set of islands for some maximizing $p$ in
\eqref{e:lin} or \eqref{e:cir}, with $\#$ alone as the additional
island in the linear case.
\end{theorem}

For example, on a binary alphabet $J_1=1$ and $J_2=3$. When
$n/k$ tends to a number strictly between two and three, the
eventual maxima are $n-2k+2$ for linear words and $n-2k$ for
circular words. Near $n=mk$, $m\ge3$ fixed, \eqref{e:scale}
compares a contribution of order $k^{m-2}$ with
$(n-mk)_+^{m-1}$. The maximum in the theorem retains the integer
offsets at this transition.

\subsection{Finite comparisons}
The length condition in Theorem~\ref{t:main} matters.
Table~\ref{tab:finite} compares the actual maxima with the two
right-hand sides, evaluated without a size restriction.
For instance, at $(14,5)$ the circular maximum is six, while
the expression in \eqref{e:cir} gives four. Agreement at
$(16,6)$ alone gives no threshold for applying the formulas.

\begin{center}
\begin{minipage}{\linewidth}
\centering\small
\refstepcounter{table}\label{tab:finite}
\textsc{Table \thetable.} Binary words and oriented necklaces, by exhaustive enumeration.
\par\smallskip
\begin{tabular}{rr rr rr}
\toprule
 & & \multicolumn{2}{c}{Linear words} & \multicolumn{2}{c}{Necklaces}\\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}
$n$&$k$& Actual & \eqref{e:lin} & Actual & \eqref{e:cir}\\
\midrule
12&5&4&4&3&2\\
14&5&6&6&6&4\\
16&6&6&6&4&4\\
18&7&6&6&6&4\\
20&8&6&6&4&4\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}

Increasing the window also reveals the order of the gaps. For
$k=8,9,10,11$ the six displayed choices of the position of the
single $1$ give $1,3,5,6$ different tables, respectively.
The four necklaces in Figure~\ref{fig:gaps} give $1,2,3,4$.
These counts refer only to the two families described above.

\subsection{Background and method}
Karhum\"aki, Puzynina, Rao and Whiteland \cite{KPRW} give a
graph-theoretic class size formula and study, in particular,
singleton classes. Huntsman and Rezaee \cite{HR} count circular
words of a prescribed type, including periodic words.
A preprint of Schubr \cite{Sch} reports the leading constant for
the largest linear class with fixed alphabet and fixed $k$. We
study growing $k$ with the word length bounded by a constant
multiple of the window. Our proof works directly with the common
factor counts. We select positions by local minima, using the
ideas of minimizers \cite{Min} and string synchronizing sets
\cite{KK}. Long intervals between selected positions are periodic.
The central issue is to count the possible orders of the intervening
pieces sharply, even when their total span approaches one full
window. A reduction of the length scale handles ratios approaching
integers.

Within the Complex Geometry of Integers series, CGI~78 \cite{H78}
uses a fixed point and a length residue to separate weighted periodic
words. CGI~80 \cite{H80} counts factorizations of a necklace under
the least cyclic shuffle. CGI~83 \cite{H83} constructs pairs of
necklaces with identical local counts and different catenary degrees.
Here we maximize the size of a whole class with prescribed local
counts, with no factorization constraint.

\section{Separating runs and exact counts}
\begin{lemma}\label{l:sent}
For $n\ge k\ge2$, adjoining $\#$ identifies each linear class
bijectively with one circular class over $\A\cup\{\#\}$.
\end{lemma}
\begin{proof}
For $|u|=k-1$, the linear count of $u$ minus the sum of the
counts of $ub$, $b\in\A$, indicates whether $u$ is the suffix.
The analogous left extensions determine the prefix. These two
words determine all circular windows containing $\#$. Conversely
the circular table gives the count of $\#$ and the counts of all
shorter words avoiding $\#$. Cutting at the unique $\#$ gives
the desired linear word and all its linear counts.
\end{proof}

\begin{lemma}\label{l:islands}
Suppose a circle has exactly $p\ge2$ maximal runs of $a$ of
length at least $k-1$, and the complementary islands have total
length $s<k$. Its circular class consists of all permutations of
that multiset of islands and all distributions of
$E=N-p(k-1)-s$ extra copies of $a$ among the runs.
If the distinct island types have multiplicities $m_1,\ldots,m_j$,
the class has size
\begin{equation}\label{e:burn}
 \frac1p\sum_{d\mid\gcd(E,m_1,\ldots,m_j)}
  \varphi(d)\frac{(p/d)!}{\prod_i(m_i/d)!}
  \binom{E/d+p/d-1}{p/d-1},
\end{equation}
where $\varphi$ is Euler's totient.
\end{lemma}
\begin{proof}
The circular count of $a^k$ equals $E$, and subtracting it from
the count of $a^{k-1}$ gives $p$. Hence $s$ is fixed. A factor of
length at most $k$ beginning and ending in non-$a$ letters lies
within a single island. In decreasing order of length, subtract
the contributions from all longer islands already found. This
recovers the multiplicity of each island, since none is longer
than $s$.

Conversely every window containing a non-$a$ letter sees such
letters from just one island. Its contribution is counted locally
by padding that island on either side by $k-1$ copies of $a$ and
counting the windows containing a non-$a$ letter there. The pure
windows have the stated count $E$. Thus all the indicated choices
work. Root the representation at an island, pairing each island
with the extra length following it. Changing the root rotates
the $p$ pairs. A rotation of order $d$ fixes precisely $d$ repeats
of a list of $p/d$ pairs, requiring divisibility of each multiplicity
and of $E$. Counting the shorter lists and averaging gives
\eqref{e:burn}.
\end{proof}

For bounded $p$ expression \eqref{e:burn} equals
\begin{equation}\label{e:penalty}
 \frac{B_p(E)}{\prod_i m_i!}+O_p\big((1+E)^{p-2}\big).
\end{equation}
For distinct islands the first term alone is exact. Taking $p$
shortest distinct islands, or $p-1$ such islands and $\#$, proves
the lower bounds in Theorem~\ref{t:main} for large $k$. Indeed
$p$ is bounded for feasible terms and these islands have bounded
total length. Since $B_p(e)=\prod_{j=1}^{p-1}(e+j)$ for $e\ge0$,
the two proposed maxima are each $(1+o(1))H(n,k)$ in the stated
range. Bounded shifts of the arguments do not affect this assertion
because $H(n,k)\to\infty$ and only boundedly many $p$ occur.

\section{Local marks and the information in the table}
We work with one circular class $\Cl$ of length $N\ge2k$. Read
positions modulo $N$, with $[i,j)$ interpreted on an unrolled
copy. Fix an integer $\tau$ with $100\le\tau<k/20$. Put
\[
 h=\lfloor\tau/5\rfloor,\qquad T=k-6\tau .
\]
A position is a candidate if the word of length $\tau$ starting
there has no positive period at most $h$. Let $A$ be the number
of candidates, known from the table of $k$-factor counts.

\begin{lemma}\label{l:marks}
One can choose a rule, common to $\Cl$, marking $O(1+A/\tau)$
positions on each circle, with the following properties.
\begin{enumerate}
\item Marking at $i$ is determined by the label
$w[i-3\tau,i+3\tau)$. Every mark is a candidate, and every
candidate is within distance less than
$h$ of a mark.
\item The table gives the multiset of every consecutive list of
marks of span at most $T$, recording labels and intervening
distances. Span is the distance from the first to the last mark.
\item The ordered labels and the successive distances determine
the circle if there is a mark. If there are none, the class is a
singleton.
\item For consecutive marks at distance $g>T$, the interval from
$\tau$ letters after the first to $\tau$ letters before the second
has a periodic extension of least period $P\le h$. The two labels
determine $P$ and a single residue for $g$ modulo $P$.
\end{enumerate}
\end{lemma}
\begin{proof}
Two doubly infinite periodic words with periods $u,v$ agreeing
on $u+v$ consecutive letters agree everywhere. Indeed comparison
at distance $v$ over $u$ starting positions gives the first word
period $v$, after which agreement on $v$ letters suffices. A
noncandidate word therefore has a unique extension of period at
most $h$. Two noncandidates within forward distance $\tau-2h$
have the same aligned extension, by their overlap. All positions
in between are then noncandidates too. Thus each nonempty run of
candidates has at least $h$ positions.

Order the distinct candidate words uniformly at random. In each
window of $h$ consecutive candidate positions mark the one with
least word in this order. The $h$ words are distinct, since two
equal ones would force a period less than $h$. Every candidate
lies in such a window. Within a candidate run the minimum changes
on shifting the window only if the old minimum leaves or the new
entry is the new minimum, of total probability at most $2/h$.
Including one initial choice per run gives expectation
$O(1+A/\tau)$, also when every position is a candidate. Fix an
order attaining this bound on a representative circle. The rule
is local within the specified label, so all circles have the same
mark count. A list of span $t\le T$ and the absence of intervening
unlisted marks can be read in $t+6\tau\le k$ letters. Summing
the corresponding table entries gives its multiplicity.

For consecutive marks at $i$ and $i+g$ with $g>6\tau$, all starts from
$i+\tau$ to $i+g-2\tau$ are noncandidates by the distance
property. Their extensions coincide, giving the asserted periodic
word on the interval $[i+\tau,i+g-\tau)$, called the core.
Its first and last $\tau$ letters are in the two labels. The
first determines the extension, and the last fixes its shift
$g-3\tau$ modulo the least period. For smaller distances the
labels already cover the gap. Thus the endpoint labels and
$g$ determine the intervening word even for a short gap
longer than $6\tau$. This proves reconstruction. With
no marks, all positions have a common short periodic extension.
Each occurring $(k-1)$-word then has a unique following letter,
so the common table forces one circle.
\end{proof}

Call distances $g>T$ long, and all the others short. By the
two-mark lists the number $p$ of long distances and the sum $S$
of short distances are fixed throughout the class. If $p>0$,
cut at the long distances to obtain $p$ nonempty lists of marks
called clusters. A single mark is allowed as a cluster of span
zero. We keep the successive distances within each cluster.
The long distances have the form $T+x_i$, where
\begin{equation}\label{e:budget}
 x_i\ge1,\qquad \sum_{i=1}^p x_i=L=N-pT-S .
\end{equation}

\begin{lemma}\label{l:clusters}
Assume $p>0$. If $S\le T$ then the multiset of clusters is
determined, and the number of cyclic orders of clusters is at most
$(p-1)!$. If $S\le 11T/10$ then the number of possible ordered
cluster lists up to rotation is $O_p(1)$, independently of the
number of marks.
\end{lemma}
\begin{proof}
When $S\le T$, the table supplies every consecutive sublist in
the clusters, since no such sublist crosses a long distance.
Starting with the greatest number of marks and subtracting
the contributions of already recovered longer whole clusters,
with multiplicity, recovers the clusters themselves.
Temporarily distinguishing copies gives the factorial bound.

Suppose $T<S\le 11T/10$. First, if any short distance exceeds
$T/5$, cut at all such distances as well. There are at most five
new cuts. The total remaining span is less than $T$, so the
same subtraction applied to sublists with steps at most $T/5$
recovers all pieces. The multiset of removed short distances is
known. Arranging at most $p+5$ pieces and restoring the cuts
gives the claimed bound.

It remains to consider short distances all at most $T/5$. From
the table one can count the occurrences of any list of span at
most $3T/5$ that constitute a whole cluster. Subtract occurrences
with an additional mark on either side at a short distance and
add back those with both extensions. The largest span queried is
$3T/5+2T/5=T$. Thus all clusters of span at most $3T/5$ are
known. At most one larger cluster remains, and its span is known
by subtraction. If its span is at most $T$, the first inversion
still applies since each individual cluster fits.

If the remaining cluster has span greater than $T$, read its
shortest prefix of span greater than $11T/20$, and the analogous
suffix. Each has span at most $3T/4$. Their occurrences at the
respective ends can be recognized by excluding a one-step
extension on the outer side, since $3T/4+T/5<T$. No other
cluster is long enough to contribute. Their spans sum to more
than $11T/10$, so these lists cover the cluster, with positions
aligned by its known span. This determines it completely.
\end{proof}

For a fixed cyclic order, label a starting cluster once and
for all. Each positive composition in \eqref{e:budget} gives at
most one circle by Lemma~\ref{l:marks}. Distinguishing copies
or using more than one description can only increase an upper
bound. In particular for $p\ge2$ and $S\le T$,
\begin{equation}\label{e:leading}
 |\Cl|\le(p-1)!\binom{L-1}{p-1}\le L^{p-1}.
\end{equation}

\section{Selecting a scale near an integer ratio}
We prove a reduction for any sequence of classes satisfying
\begin{equation}\label{e:large}
 N\le Ck+1,\qquad N-2k\to\infty,\qquad
 |\Cl|\ge c_0 H(N,k)
\end{equation}
for some fixed $c_0>0$. We may pass to subsequences throughout.
A shift of the length by one changes $H$ by a factor $1+o(1)$
under these conditions.

\begin{lemma}\label{l:scale}
After passage to a subsequence there is a choice of scales and
marks with constant $p\ge2$ and
\begin{equation}\label{e:good}
 R=N-pk\to\infty,\qquad \tau=o(R),\qquad
 R\le k+o(k),\qquad S\le T .
\end{equation}
\end{lemma}
\begin{proof}
Pass to $N/k\to c\in[2,C]$. Choose
\[
 Q=(\log (N-2k))^{1/3},
 \qquad \tau_0=\lfloor k/Q\rfloor .
\]
At this initial scale there are $O_C(Q)$ marks. At any scale
with this bound, their cyclic orders and the placement of all
short distances admit at most
$\exp(O_C(Q\log(Q+1)))=k^{o(1)}$ choices, since the two multisets
are known and the long slots can be indicated. When $p\ge1$
the sum of long distances is fixed, giving the crude estimate
\begin{equation}\label{e:crude}
 |\Cl|\le k^{(p-1)_++o(1)} .
\end{equation}
This also holds for $p=0$, using the full list or the unmarked
case of Lemma~\ref{l:marks}.

If $c$ is nonintegral, let $m=\lfloor c\rfloor$. Then
$H(N,k)\asymp k^{m-1}$. At scale $\tau_0$ we have $p\le m$
by length, and \eqref{e:crude} forces equality. Hence
$S\le N-mT<T$ eventually and \eqref{e:good} follows.

Now suppose $c=m$ is an integer. Put $\delta=(N-mk)_+$.
At all scales used below $p\le m$. If $m\ge3$, then
\[
 H(N,k)\asymp_m\max\{k^{m-2},\delta^{m-1}\}.
\]
If $m=2$, $H(N,k)=\delta\to\infty$. Here the choice of $Q$
makes the order count $\exp(O_C(Q\log(Q+1)))=\delta^{o(1)}$.

At any stage with $O_C(Q)$ marks, \eqref{e:crude} excludes
$p\le m-2$ when $m\ge3$. For $m=2$, $p\le1$ gives at most
$\delta^{o(1)}$ circles and is excluded as well. If $p=m-1\ge2$,
then $S\le N-pT\le(1+o(1))T$. If $S>T$,
Lemma~\ref{l:clusters} and \eqref{e:budget} give
$O_m((1+L)^{m-2})$ circles, where $L\le\delta+6m\tau=o(k)$.
This contradicts \eqref{e:large}. Thus $S\le T$ and this scale
works, since $N-(m-1)k\sim k$.

It remains to treat $p=m$. At this scale
$S\le\delta+6m\tau=o(k)$, so the factorial bound applies.
Set $t=\max(100,\lceil\delta/Q\rceil)$. While $\tau>2t$,
if some representative has all $m$ long cores of least periods
at most $\tau/20$, pass to $\tau'=\lfloor\tau/2\rfloor$ and
choose marks afresh. To justify this operation, the length
outside those cores on that representative is at most
$\delta+8m\tau$. Since
$\lfloor\tau'/5\rfloor\ge\lfloor\tau/20\rfloor$, each
$\tau'$-word lying inside a core is a noncandidate.
At most $m(\tau'-1)$ starts inside the cores cross a right
endpoint. The new candidate count is therefore at most
$\delta+8m\tau+m(\tau'-1)$, allowing $O_m(1+\delta/\tau)=O_m(Q)$
marks by Lemma~\ref{l:marks}. This estimate concerns the new
table rule for the entire class. No orders from earlier scales
need to be recorded. Indeed, each scale gives a bound on the
entire original class. The new scale is at least $t$ whenever
we halve, and the number of marks remains $O_C(Q)$ with a
constant independent of the step. After each change apply the preceding tests
for $p<m$ again.

If the required representative fails to exist while $\tau>2t$,
each realized order has one long distance with period greater than
$\tau/20$. The order determines the residue constraint. All long
distances range in intervals of length $O_m(\delta+\tau)$.
The restricted one has $O_m(1+\delta/\tau)$ choices, and we
can use the sum to determine one other. Thus
\[
 |\Cl|=O_m\big((1+\delta/\tau)(\delta+\tau)^{m-2}\big).
\]
For $m=2$ this is $O(Q)=o(\delta)$. For $m\ge3$ and
$\tau\ge\delta$ it is $o(k^{m-2})$. If $\tau<\delta$, it is
$O_m(Q\delta^{m-2})$, which is $o(k^{m-2})$ for
$\delta\le\sqrt k$ and $o(\delta^{m-1})$ otherwise.
Each case contradicts \eqref{e:large}.

Finally, with $p=m$ and $\tau\le2t$, \eqref{e:leading} forces
$\delta\to\infty$, since $L\le\delta+6m\tau$ and $H(N,k)$
diverges. Hence $R=\delta$ and $\tau=o(R)$. Passing to a
subsequence to fix the stopping value of $p$ proves the lemma.
\end{proof}

\section{Rigidity above half the leading term}
\begin{proof}[Proof of Theorems~\ref{t:structure} and \ref{t:main}]
By Lemma~\ref{l:sent} we need only circular tables, possibly with
a unique $\#$. Consider a sequence of classes above the threshold
of Theorem~\ref{t:structure} with $n-2k\to\infty$. After passing
to subsequences as in Lemma~\ref{l:scale}, we may write
\[
 H=H(N,k),\qquad |\Cl|>(1/2+\alpha/2)H,\qquad
 L=R+6p\tau-S\le R+o(R).
\]
By \eqref{e:leading} and $H\ge R^{p-1}$, we have
$L\gg_p R$ and $R^{p-1}\asymp H$. Thus $S\le(1-c_p)R$ for
some $c_p>0$ and all large indices. In particular
\begin{equation}\label{e:small}
 S+2p\tau<k-1
\end{equation}
by \eqref{e:good}.

Fix one of at most $(p-1)!$ cyclic cluster orders. Within this
order the endpoints of each long gap have fixed labels.
The labels fix the period of each core and, for period one,
its letter. We can therefore use the first applicable case below
for the whole order. The third estimate discards short excesses
when all cores have the same constant letter.
\begin{enumerate}
\item If one core has least period at least two, its $x_i$ is in
one residue class modulo an integer at least two. Fixing $p-2$
other coordinates leaves an interval for $x_i$ and the last
coordinate is then forced. At most half the interval, up to one
extra choice, can be used. This gives at most
\[
 \tfrac12\binom{L-1}{p-1}+O_p(L^{p-2})
\]
possibilities, uniformly in the period.
\item If the cores are constant but use at least two letters,
there are $O_p(L^{p-2})$ possibilities. Indeed the words outside
the cores are fixed by the clusters and labels. The count of
one core letter fixes the sum of the lengths of its cores.
Together with the total, this determines two lengths belonging
to different letters once the others are given.
\item The number of compositions with some long distance at
most $k+2\tau$ is $O_p(\tau L^{p-2})$, since then some
$x_i\le8\tau$.
\end{enumerate}
If no representative had all cores constant in the same letter
and all long distances greater than $k+2\tau$, these estimates
would give
\[
 |\Cl|\le \tfrac12 L^{p-1}+O_p((1+\tau)L^{p-2})
          \le (1/2+o(1))H ,
\]
a contradiction.

Take such a representative and denote the common letter by $a$.
It cannot be the unique $\#$. Each core lies in a run of $a$ of
length at least $k-1$. Between successive cores there is a mark.
Its length-$\tau$ candidate word fits between those cores and
contains a letter other than $a$, since a constant word has
period one. The runs are therefore distinct. By \eqref{e:small}
the total length outside the cores is less than $k-1$, so there
are no further runs of that length and the complementary islands
have total length $s<k$.

Lemma~\ref{l:islands} now applies to the entire class. Its extra
length is $E=R+p-s\le R+p$. If any island type repeats,
\eqref{e:penalty} gives $|\Cl|\le(1/2+o(1))H$, again impossible.
Thus all islands are distinct and the class has precisely the
form \eqref{e:form}. If the asserted structure failed for
arbitrarily large $n-2k$, the same argument on a sequence of
failures would give a contradiction. This proves the uniform
structure assertion.

The lower bounds in Section~2 put every maximizing class above
the threshold, for example with $\alpha=1/4$, once $n-2k$ is
large enough. For fixed $p$ its cardinality is strictly increasing
in the nonnegative integer $E$. In the circular problem
$s\ge J_p$. In the linear problem exactly one island contains
$\#$, so $s\ge1+J_{p-1}$. Both bounds are attained using the
shortest distinct islands as in Section~2. Substitution gives
the exact maxima, including the equality conditions, and
\eqref{e:scale} gives their common asymptotic.
\end{proof}

\subsection{Sharpness for every fixed ratio bound}\label{s:sharp}
Fix $C>2$, choose $0<\theta<\min(1,C-2)$ and take
$n/k\to 2+\theta$. Write $d=n-2k$. Eventually
$H(n,k)=d$ and only $p=2$ contributes in
\eqref{e:lin} and \eqref{e:cir}. For any fixed alphabet size
$q\ge2$, the two maxima then satisfy
\[
 M_{\rm lin}=d+2,\qquad M_{\rm cir}=d+3-J_2\le d+1 .
\]
Choose two distinct letters $a,b$.

\smallskip
\noindent\textit{Necklaces.}
For even $n$, take two identical islands $b,b$ separated by
runs of $a$ of lengths at least $k-1$. There are $d$ extra
letters to distribute. Interchanging the two gaps amounts to
a rotation, so the class has size $d/2+1$ by
Lemma~\ref{l:islands}. Only $a$ occurs often enough to be
the separating letter. Its two long runs force the repeated
islands, since an island of length less than $k$ cannot contain
an internal run of $k-1$ copies of $a$.

\smallskip
\noindent\textit{Linear words.}
For odd $n=2r+1$ put
\[
 w_i=(ab)^i a(ab)^{r-i},\qquad
 2i+1\ge k-1,\qquad 2(r-i)\ge k-1.
\]
The two alternating pieces $(ab)^i a$ and $(ab)^{r-i}$
meet in the unique pair $aa$. Each possible offset of that pair
in a length-$k$ window occurs once, and the offset determines
the entire window. Each remaining window lies in a single piece.
The pieces start with $a$, have fixed parities of length and
contribute $2i+2-k$ and $2(r-i)+1-k$ alternating windows.
These two counts have fixed sum and fixed parities, so the total
number starting in either phase is independent of $i$.
The common suffix of length $k-1$ gives all shorter counts
recursively by summing over right extensions.

Conversely, the letter and pair counts exclude all other letters
and require one $aa$ and no $bb$. The common alternating prefix
and suffix of length $k-1$ from Lemma~\ref{l:sent} force precisely
the displayed form and the two inequalities. The number of choices is
\[
 r-\left\lceil\frac{k-2}{2}\right\rceil
  -\left\lceil\frac{k-1}{2}\right\rceil+1
 =r-k+2=\frac{d+3}{2}.
\]
No constant run has length greater than two, even after adjoining
$\#$. For instance, $n=21$ and $k=8$ give $i=3,4,5,6$.

In both models the class size strictly exceeds half the maximum
for all sufficiently large indices and the ratio tends to one half.
Neither family has the structure of Theorem~\ref{t:structure}.
Thus the fixed positive margin above one half cannot be dropped,
even for a prescribed $C>2$.

\section*{Computational checks}
The accompanying program \texttt{anc/verify.py} checks
Table~\ref{tab:finite}, the refinements of the two example
classes, the rotation count in \eqref{e:burn} and finite
instances of the sharpness constructions. These checks give
no numerical value of the threshold $D(q,C)$.
The file \texttt{anc/results.txt} records the output.

\section*{Research direction and AI assistance}
Rui Hao directed this research on local counts in words and necklaces. He approved the comparisons for linear words and necklaces and the study of the sharpness of the one-half threshold.

ChatGPT and Codex assisted with the mathematical arguments, the example using alternating words, the literature search, the numerical checks and the writing. AI generated most of the manuscript.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted to use this work for AI training or fine-tuning.

\end{document}